\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.03in,top=1.02in,bottom=1.04in,headheight=15pt,headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{teal}{HTML}{11645F}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Exact worst-case scores in the one-round discrete Voronoi game on a line},pdfauthor={Joshua Wicoff},
 pdfsubject={Exact voter guarantees and a counterexample to the facility advantage conjecture},
 pdfkeywords={Voronoi game, facility location, worst-case score, facility advantage}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{10pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\adv}{k^*(\ell)}
\newcommand{\ban}{https://faculty.wharton.upenn.edu/wp-content/uploads/2019/06/Discrete_Voronoi_Game_1D.pdf}
\newcommand{\mah}{https://arxiv.org/abs/2609.24936v1}
\begin{document}
\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink} Exact worst-case scores in the one-round\\[3pt] discrete Voronoi game on a line\par}
\vspace{3pt}
{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small
\lead{Abstract}In the one-round discrete Voronoi game on a line, the first player needs exactly $2\ell-1$ facilities to guarantee at least half the votes against $\ell$ responding facilities. This disproves Maharaj's Conjecture 1 for every $\ell\ge 3$. We determine the worst-case score for every electorate size and both facility budgets. The electorate with one vote at each of $1,2,4,\ldots,2^{n-1}$ attains the bound for every pair of budgets. Against $2\ell-2$ first-player facilities, the smallest electorate on which the responder can force a strict majority has $2\ell^2-1$ voters for $\ell\ge 2$. In particular, seventeen voters are necessary and sufficient for four facilities to fail against three.
\par\endgroup
\sect{1}{Why Four Facilities Can Lose to Three}
A finite multiset of voters lies on the real line. Player $P$ places $k$ distinct facilities, then $Q$ places $\ell$ distinct facilities after seeing $P$'s choice. Sites may be anywhere on the line, including at voters. Each voter goes to the nearer player, with all distance ties going to $P$. Thus $P$ wins the game by retaining at least half the votes. Both budgets are positive integers.

Maharaj \cite[Definition~1]{maharaj} asks for the least $k=\adv$ that guarantees a win for $P$ on every electorate. His Theorem~3 gives $\adv\le 2\ell-1$. His Conjecture~1 predicts $\ell+1$ for $\ell\ge2$. The first disagreement is at $\ell=3$, where the question is whether four facilities suffice.

Take the seventeen voters $1,2,4,\ldots,65536$. For \emph{any} four real sites of $P$, split the line at these sites into five groups, including each cut point in the group to its left. Suppose a group ends at a site $b$ and has at least two voters. One reply at its first voter $x$ wins every voter in the group except possibly the last. Indeed, for every voter $v$ before the last, the next voter lies at or beyond $2v$ and at or before $b$, so
\[
             v-x < v \le b-v .
\]
Every earlier site of $P$ is strictly to the left of $x$. Empty groups and singletons need no reply for this guarantee. If there are voters on the rightmost ray, a reply at its first voter wins them all.

The five guarantees sum to at least $17-4=13$. The largest three must sum to at least nine. Otherwise the third largest is at most two, giving a total at most $8+2+2=12$. Thus $Q$ can always win a strict majority.
\begin{center}
\includegraphics[width=\linewidth]{ranks.pdf}\par
\raggedright\small
\textbf{Figure 1.} Voters by rank, with rank $i$ at $2^{i-1}$. For this placement of $P$, the three replies shown win the first three groups apart from their endpoints. The gaps have sizes $3,3,3,2,2$, so $Q$ cannot win more than nine. The argument above covers every placement of $P$.
\end{center}
\newpage
\sect{2}{The Exact Worst-Case Score}
Write $\operatorname{dist}(v,S)=\min_{z\in S}|v-z|$. For an electorate $V$, let $w(V,P,Q)$ count, with multiplicity, the voters $v$ with $\operatorname{dist}(v,Q)<\operatorname{dist}(v,P)$. We use $P,Q$ also for the players' sets of sites. A reply coinciding with a site of $P$ wins nothing and can be moved to a fresh point without losing any votes. Define
\[
 R(n,k,\ell)=\max_{|V|=n}\ \min_{|P|=k}\ \max_{|Q|=\ell} w(V,P,Q).
\]
The extrema exist because all scores lie in $\{0,\ldots,n\}$. The outer maximum asks for the electorate most favorable to the responder. Algorithms for the game on a given input address a different question \cite{banikline,deberg}.

\lead{Theorem 1}For $n\ge0$ and $k,\ell\ge1$, set $d=k+1$, $h=\min(\ell,d)$ and divide
\[
        \max(n-k,0)=ds+r,\qquad 0\le r<d.
\]
Then
\[
       \boxed{\displaystyle R(n,k,\ell)=hs+\min(h,r).}
\]
For $n>0$ the same electorate $\{2^i:0\le i<n\}$ attains the maximum for every $k,\ell$.

\lead{Proof}If $n\le k$, player $P$ occupies every distinct voter position and fills the remaining places arbitrarily. No voter can be won by $Q$. Henceforth $n>k$.

\lead{Upper bound by rank separators}Refine the balanced placement in Maharaj \cite[Lemma~8]{maharaj}. Sort the votes, retaining repetitions. Divide the list into $d$ blocks separated by $k$ single reserved votes, with $r$ blocks of size $s+1$ and the rest of size $s$. Place a facility at every distinct reserved coordinate. All voters at these coordinates are protected, even those whose ranks were not reserved.

Each open gap between successive distinct sites draws its voters from a single block. Indeed, take the last reserved rank at the left site and the first at the right. These are consecutive in the list of reserved ranks. The exterior rays use the initial and final blocks. Thus different nonempty gaps use different blocks, even if some reserved coordinates coincide. Fill any spare places of $P$ with fresh sites, which can only help $P$.

A site of $Q$ cannot win across a reserved site, since that site is closer to the voter. At most $h$ of the original blocks can contribute votes to $Q$, whose score is therefore at most the sum of the $h$ largest block sizes, namely $hs+\min(h,r)$.

\lead{Matching response}Use successive powers of two. Banik et al.\ \cite{banikalt} used this spacing and a closely related capture argument in an alternating game that excludes sites on voters. Here the half-open groups in Section~1 handle voters on sites as well. Each of the first $k$ groups guarantees its size minus one, or zero if empty. The final group guarantees its full size. Positive guarantees use distinct sites outside $P$, so any selection is simultaneous. Additional sites never destroy a strict win.

Sort the $d$ guarantees in decreasing order. They total at least $n-k=ds+r$. If the $h$-th is at least $s+1$, the top $h$ total at least $h(s+1)$. Otherwise the remaining $d-h$ total at most $(d-h)s$, leaving at least $hs+r$ for the top $h$. Either way $Q$ can secure $hs+\min(h,r)$ votes, filling any unused places arbitrarily with fresh sites.\fin
\newpage
\sect{3}{The Sharp Facility Advantage}
\lead{Theorem 2}For every $\ell\ge1$, the least budget guaranteeing $P$ at least half the votes on every finite electorate is
\[
                         \adv=2\ell-1.
\]
For $\ell\ge2$, the smallest electorate on which $Q$ can force a strict majority against $k=2\ell-2$ has $2\ell^2-1$ voters. On that electorate $Q$ can force $\ell^2$ votes.

\lead{Proof}First let $k=2\ell-1$. Write $n=2\ell a+b$, where $0\le b<2\ell$. If $a=0$ all votes can be protected. Otherwise
\[
           n-k=2\ell(a-1)+(b+1).
\]
In a balanced division into $2\ell$ blocks, no block has more than $a$ voters, including when $b+1=2\ell$. Theorem~1 gives $R\le\ell a\le n/2$. In particular a tie in the vote count suffices. This also settles $\ell=1$, since budgets are positive.

Now take $\ell\ge2$ and $k=2\ell-2$. For $n\le k$ there is no strict majority for $Q$. For $n>k$, write $n-k=(2\ell-1)s+r$ with $0\le r<2\ell-1$. By Theorem~1,
\[
 2R-n=s-(2\ell-2)+2\min(\ell,r)-r
      =s-(2\ell-2)+\ell-|r-\ell|.
\]
For $s\le\ell-2$ this is nonpositive. At $s=\ell-1$ it is positive exactly for $r=\ell$. Increasing $n$ increases the pair $(s,r)$ in lexicographic order, so the first strict majority occurs at
\[
       n=(2\ell-2)+(2\ell-1)(\ell-1)+\ell=2\ell^2-1 .
\]
Here $R=\ell(\ell-1)+\ell=\ell^2$. Fewer sites cannot improve $P$'s guarantee, since any placement can be extended. This proves both claims.\fin

\lead{Consequences}Maharaj's Conjecture~1 holds at $\ell=2$ and fails for every $\ell\ge3$. The four-against-three searches reported in \cite[\S5]{maharaj} went up to sixteen voters in one range and fifteen in the other. No choice of real voter coordinates, even with repetitions, could have yielded a counterexample in those ranges. At $n=16,17,18$, the respective worst-case scores for $Q$ are $8,9,9$. Thus a strict majority at the minimum need not persist when one more voter is allowed.

\lead{Construction cost}Given sorted voters, a scan selects the reserved ranks and merges equal coordinates. For sorted first-player sites on the powers-of-two instance, a merge finds the group sizes and first voters. Bucket the guarantees by size from $0$ to $n$ to select the largest $h$. Each construction uses $O(n+k+\ell)$ operations on the sorted inputs in the real-RAM model. Spare sites can be placed past all input coordinates. These are arithmetic operation counts. Writing the coordinates in binary incurs a separate bit cost.

\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical argument, internal checks and manuscript. The proof has not been independently verified by a human.
\par\endgroup
\begingroup\footnotesize
\renewcommand{\refname}
\endgroup
\end{document}